%% file: NOREL_v4.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,graphicx,xcolor,microtype}
\usepackage{listings}
\usepackage{fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,breaklinks]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\W}{\mathcal W}

\hypersetup{pdftitle={Nonconvex torus constructions for four weighted progression equations},
 pdfauthor={Robert Barritz},pdfsubject={Version 4; formally verified weighted progression bounds}}
\usepackage{aimr-frontmatter}
\PaperTitle{Nonconvex torus constructions for four weighted progression equations}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{4}
\PaperEditionDate{7 December 2026}

\begin{document}
\thispagestyle{plain}
\PaperTitleBlock
\begin{abstract}
We construct a torus potential for simultaneous avoidance of
$x+z=2y$, $x+2z=3y$, $x+3z=4y$ and $2x+3z=5y$.
A convex support in $[0,1)^d$ has volume at most $5^{-d}$ under the four
positive quadratic-defect inequalities, and the open cube attains this bound.
In the plane, nine open polygonal components support a bounded potential
on area $0.0421367187596048339\ldots>1/25$. A variance-sensitive transfer gives
a subset of $\{1,\ldots,N\}$ avoiding all four equations nontrivially, of size at least
$A(\log N)^{1/4}N\exp(-\beta\sqrt{\log N})$ for every $N\ge2$, with explicit
$A>0$ and $\beta<3.559121094$. The classical no-carry coefficient
$2\sqrt{2\log5}$ applies to the larger family of positive weights of sum at most five.
For $200000\le\log N\le5000000$, our effective bounds exceed the maximum of ten earlier variance formulas and two earlier effective bounds by more than one fifth, each comparison being made on its proved range. On a specified
rectangle we reduce the upper bound on the gain from measurable replacements
by about $12.45\%$ relative to version~3. On a separate patch, adding even
one point rules out a common globally convex potential with the specified folds.
\end{abstract}

\PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.}
Codex independently rebuilt the proofs from source using the same mathematical data.
The convex ceiling assumes a finite real-valued potential and positive margins;
the largest possible area for a nonconvex support remains open.
No human mathematical examination is documented.}

\section{Introduction}
Let $R_{\W}(N)$ denote the maximum cardinality of a subset of
$\{1,\ldots,N\}$ containing no nonconstant solution of any equation
\begin{equation}\label{eq:four-equations}
 ax+bz=(a+b)y,\qquad
 (a,b)\in\W:=\{(1,1),(1,2),(1,3),(2,3)\}.
\end{equation}
Each equation is forbidden separately; all ordered triples are considered.
The same notation will never denote the midpoint-only extremal problem.
All logarithms in this paper are natural unless a base is displayed.

The sphere construction originating with Behrend~\cite{Behrend1946} avoids these equations by preventing carries
in a digit box and then restricting a strictly convex function to a narrow
level set. Here the basic object is a support together with a potential
whose quadratic defect remains positive even in the presence of permitted
modular carries. This creates two questions: how large such a support can
be if it is convex, and whether a nonconvex support can exceed that ceiling.
We answer both for the family~\eqref{eq:four-equations}.

The convex-support bound is $5^{-d}$ and is sharp in every dimension.
In particular, $1/25$ is the sharp planar ceiling for convex supports in
this support-and-potential model.
Its proof is a finite cancellation argument, so it requires no regularity
of the potential. The explicit two-dimensional witness has area
$\alpha=0.0421367187596048339\ldots$, which exceeds the convex ceiling by
approximately $5.3418\%$. It uses the physical folds $(0,0)$ and $(4/5,1/5)$
only to define the potential. Every required inequality retains the
ordinary difference of the representatives in the canonical unit square. After subtraction of the remote fold, all three remote polygons lie inside main host 3. Thus a portion of that host contributes area twice in physical coordinates while using the same potential values.

The integer consequence uses the individual equation margins rather than
only their minimum. Its variance-sensitive form makes the cost of the
potential explicit. Larger area improves the eventual exponential
coefficient, whereas smaller variance can give the stronger bound at
finite $N$. For the two unrounded bounds compared in
Section~\ref{sec:variance-transfer}, the centered square gives the larger
formula below the crossing at $\log_{10}N\approx38829.16$; the new witness
gives the larger formula above it. Thus the coefficient improvement
concerns eventual growth, despite the $5.34\%$ area gain.

\paragraph{Proof strategy and intended reader.}
The paper is aimed at an additive combinatorialist familiar with tori and
convexity; no background in dual certificates is assumed. The argument has
three parts. First, a fifth-lattice collision in an open convex set extends
to a short arithmetic chain. Summing its midpoint inequalities and two
repeated-endpoint inequalities cancels every potential value, giving the
convex obstruction. Second, a disconnected support can avoid those chains:
translating its remote pieces only inside the potential places them near
the main pieces in folded coordinates, while the actual support occupies
more physical area. The difficulty is to control every modular carry
without replacing the physical endpoint distance; Section~\ref{geo:certificates}
reduces that task to explicit nonnegative rational identities. Third,
a narrow slice of the summed potential forces any weighted relation to
have nearby endpoints. A suitably separated integer orbit in the torus
then pulls that slice back to a relation-free subset of an interval.
For local changes to the witness we use two other tests. A translated finite obstruction charges additions to deleted seed area. For a proposed patch outside that region, a positive combination of convexity and equation inequalities eliminates every potential value.

\input{sections/comparison_sections.tex}

\input{sections/geometry_sections.tex}

\input{sections/transfer_sections.tex}

\input{sections/reviewed_extensions.tex}

\input{sections/patch_obstructions.tex}
\input{sections/singleton.tex}

\section{Scope, further extensions, and assurance}\label{sec:scope}
The convex theorem is a limitation of the stated support-and-potential
model, not an upper bound for every construction of relation-free integer
sets. The explicit nonconvex support is not claimed to have maximum area.
In particular, its area is smaller than $17/400$, the area of seventeen whole cells on a $20\times20$ grid, and neither that target
nor global nonconvex optimality is resolved here. The potential is not
claimed to minimize variance on its support.

\paragraph{Arithmetic motivation and scope.}
The question was motivated by bounded-coefficient relation avoidance
in an arithmetic construction of sparse places.  Kadlec's
signed-\texttt{NoRel} result~\cite[Section~2]{Kadlec2026} is uniform in
the coefficient bound, and the pinned arithmetic
supplier~\cite{GrhLeanSupplier2026} uses all positive weights of sum
at most $2\ell_0(s)$, a bound growing with the scale, before passing to
prime-power orbit conditions.  Our fixed four-equation result does
not provide that growing family.  It has no asserted implication for
the Riemann hypothesis or for simplification of its arithmetic
architecture.

\subsection*{Research standard, status and verification}
The author follows his published \emph{AI Assisted Mathematical Research Public
Release Standard} (AIM-R), version~2.6, editorial edition~2~\cite{BarritzAIMR2026},
and its readability guide~\cite{BarritzReadability2026}. The nineteen numbered
results are mechanically established under that standard. The ten-profile bound
uses each profile's own support law and dimension threshold. The seam theorem
constructs a continuous representative agreeing with the potential at rational
host points. The extension to the boundary of a finite convex hull assumes
boundedness on its interior.

\paragraph{AI assistance and human examination.}
Robert Barritz directed the research and is responsible for the manuscript and
its corrections. GPT and Codex assisted with the mathematics, formalization,
computation and writing. Claude provided adversarial AI review of the manuscript,
including the fixed-point boundary limit, hostwise rescaling, and measurable
deletion. In final review Claude checked the correspondence between the printed
and formal statements, and GPT independently reconstructed all 945 seed
certificate identities. The report identifies the examinations and their limits.

\paragraph{Tools and computational resources.}
Lean~4.35.0 with pinned Mathlib checks the formal proofs. Their transitive
axioms are classical choice, quotient soundness and propositional extensionality.
Python checks the rational certificates and numerical bounds independently of
the optimization that produced the witness.

\paragraph{Supporting material and reuse.}
The accompanying \path{NOREL_H3_v4_Support.zip} contains \path{README.md}
and the \emph{Verification and Reproducibility Report} at \path{verification/REPORT.md}.
The report links the printed results to their formal statements and gives
instructions for the certificate checks and full Lean replay.
Version~3 is archived at \url{https://doi.org/10.5281/zenodo.24638714}.
Original text, code and data are offered under CC0~1.0, subject to third-party rights.

\subsection*{Comments and Corrections}
Comments, questions and suggested corrections are welcome through the research
feedback form at \url{https://tally.so/r/XxVr7O}. Please identify the edition
and the statement or page concerned. Released editions are preserved, and
substantive corrections are linked to the version they affect.

\appendix
\input{sections/witness_appendix.tex}

{\footnotesize\raggedright
\bibliographystyle{plainnat}
\bibliography{references}
}
\end{document}

%% file: sections/comparison_sections.tex
\paragraph{Relation to torus constructions.}
Our starting point is the torus-block and bounded-potential method of
Elsholtz, Hunter, Proske and Sauermann~\cite[Proposition~2.2]{EHPS2024}.
For the midpoint equation they construct a measurable planar support of
area arbitrarily close to $7/24$ with a bounded potential whose modular
convexity gap controls the squared distance between the endpoints.
For the midpoint equation, Elsholtz and Roth~\cite{ElsholtzRoth2026} also lift reducible torus sets through higher dimensions to obtain a stronger bound for three-term progression avoidance.
Barritz~\cite{Barritz2026} subsequently gave an exact-certificate
construction for the midpoint and $1{:}2$ weighted equations on $65$
open cells of a $24\times24$ grid.  The present construction addresses
all four equations in $\mathcal W$ with one potential.  Its rational data and
finite certificates accompany a sharp convex-support volume bound,
which explains why exceeding $1/25$ requires a nonconvex planar support.

\paragraph{The classical comparison.}
Simultaneous weighted avoidance is a classical consequence of the
sphere construction; see, for example,
F\"uredi--Ruszink\'o~\cite[Lemma~2.2]{FurediRuszinko2013}.
An explicit digit count is given by
Yekhanin~\cite[Definition~2.1 and Lemma~2.3]{Yekhanin2026}:
for every $K,h,m$ in the stated ranges there is a set in
$[0,(Kh)^m)$ of size at least $h^m/(m(h-1)^2+1)$ avoiding every
positive-weight equation of coefficient sum at most $K$.
Optimizing the leading loss at $K=5$ gives the natural-log coefficient
$2\sqrt{2\log5}$.  We improve this specified guarantee for the four
equations in $\mathcal W$; the larger coefficient-sum-five family also contains
$(1,4)$ and is not asserted to be covered by our construction.

\paragraph{Signed relations.}
Over the integers, avoidance of the equations in $\mathcal W$ is equivalent to
the signed coefficient-three condition
\[
 j(s_2-s_1)\ne i(s_3-s_1)
 \qquad(0<|i|,|j|\le3,\ i\ne j)
\]
for ordered triples of distinct elements.  Indeed, changing the sign,
permuting the variables and dividing by the common divisor reduces the
coefficient triple $(i-j,j,-i)$ to exactly the four primitive pairs in
$\mathcal W$.  This reduction is made in the integers before the torus pullback;
division by a common coefficient is not valid for arbitrary torus
congruences.  The support/potential theorem therefore states precisely
the four modular equations and includes repeated endpoints.

\paragraph{Concentration and transfer.}
The concentration estimate used below is the lower bound in
Bobkov--Chistyakov~\cite[Corollary~2.2 and the accompanying remark]{BobkovChistyakov2015}; it requires
no log-concavity.  We include a proof for the half-open windows used in
the transfer.  The positive quarter-power logarithmic prefactor has
precedent in Elkin's refinement~\cite{Elkin2008} and Green--Wolf's torus
proof~\cite{GreenWolf2008}.  Our use of these established ingredients
keeps track of the equation-dependent margins and the exact variance
of the certified potential.

In comparing systems of equations, the quantifiers matter:
Shapira~\cite[Section~1.2]{Shapira2006} studies avoidance of a common
solution to a system on the same variables.  Here a set must avoid a
nonconstant solution to each of four equations separately.

The convex-volume theorem concerns supports admitting the stated
potential inequalities.  We make no optimality claim for general
nonconvex supports or for arbitrary relation-free subsets of an
integer interval.

%% file: sections/geometry_sections.tex
\section{Admissible supports and the convex barrier}\label{geo:barrier-section}

\subsection{The pointwise problem}\label{geo:problem}

Put
\[
 \mathcal W=\{(1,1),(1,2),(1,3),(2,3)\}.
\]
For a set $T\subset[0,1)^d$, a function $f:T\to\mathbb R$ and positive
constants $c_{a,b}$, the required inequalities are
\begin{equation}\label{geo:admissibility}
 ax+bz-(a+b)y\in\mathbb Z^d
 \quad\Longrightarrow\quad
 af(x)+bf(z)-(a+b)f(y)\ge c_{a,b}\lVert x-z\rVert_2^2
\end{equation}
for every $(a,b)\in\mathcal W$ and every \emph{ordered} triple
$(x,y,z)\in T^3$.  Repeated points are included because distinct integer endpoints can have coincident coordinates in a tensor block.  Throughout,
$x,y,z$ denote their canonical representatives in $[0,1)^d$; the norm in
\eqref{geo:admissibility} is neither a shortest torus distance nor a distance
between folded coordinates.  A positive common margin is obtained by taking
$c=\min_{(a,b)\in\mathcal W}c_{a,b}$.

The construction below has a measurable support of positive area and a
bounded Borel potential.  The obstruction in this section holds under weaker
assumptions on the potential: it requires only that $f$ be real-valued at
every point of $T$, with no regularity assumption on $f$.

\begin{lemma}[A finite cancellation]\label{geo:finite-cycle}
Suppose \eqref{geo:admissibility} holds with a positive common margin $c$.
There cannot be a nonzero vector $v\in(1/5)\mathbb Z^d$, an integer $k\ge1$,
and points
\[
 p_i=x+\frac{i}{k}v\in T,\qquad i=0,\ldots,k+1.
\]
\end{lemma}

\begin{proof}
For $i=1,\ldots,k$, the midpoint relation holds in $\mathbb R^d$, so
\[
 f(p_{i-1})+f(p_{i+1})-2f(p_i)
 \ge \frac{4c\lVert v\rVert_2^2}{k^2}.
\]
The sum of these $k$ inequalities is
\begin{equation}\label{geo:telescoping}
 f(p_0)-f(p_1)-f(p_k)+f(p_{k+1})
 \ge \frac{4c\lVert v\rVert_2^2}{k}.
\end{equation}
The $(2,3)$ triples
$(p_k,p_0,p_k)$ and $(p_1,p_{k+1},p_1)$ have carries $5v$ and $-5v$,
respectively.  Their endpoint distances are zero.  Multiplying each of
their inequalities by $1/5$ and adding gives
\[
 f(p_k)-f(p_0)+f(p_1)-f(p_{k+1})\ge0.
\]
Adding this to \eqref{geo:telescoping} cancels every value of $f$ and yields
$0\ge4c\lVert v\rVert_2^2/k>0$.
\end{proof}

\begin{theorem}[Sharp convex-support bound]\label{geo:convex-volume}
Let $d\ge1$ and let $T\subset[0,1)^d$ be convex.  If a real-valued function
on $T$ satisfies \eqref{geo:admissibility} with a positive common margin,
then
\[
 |T|\le 5^{-d}.
\]
The bound is attained by $T=(0,1/5)^d$ with a centered quadratic potential.
\end{theorem}

\begin{proof}
Write $C=\operatorname{int}T$.  If $T$ has positive $d$-dimensional volume,
it has nonempty interior: otherwise its affine hull has dimension less
than $d$, since a simplex spanned by $d+1$ affinely independent points of
$T$ would have interior in $T$.  Choose $x_0\in C$ and an open ball
$B(x_0,r)\subset T$.  Convexity implies
\[
 x_0+\lambda(T-x_0)\subset C,\qquad 0<\lambda<1,
\]
because a ball of radius $(1-\lambda)r$ about each displayed point lies
in $T$.  Hence $|C|\ge\lambda^d|T|$ for every such $\lambda$, and
$|C|=|T|$.  The zero-volume case requires no further argument.

If $x,x+v\in C$ for a nonzero $v\in(1/5)\mathbb Z^d$, openness ensures
that $x+(1+1/k)v\in C$ for all sufficiently large integers $k$.
Convexity then supplies the entire finite chain in
Lemma~\ref{geo:finite-cycle}, a contradiction.  Thus $C$ contains no two
points whose difference is a nonzero fifth-lattice vector.

Let $D=[0,1/5)^d$.  For $u\in D$, the multiplicity
\[
 M(u)=\sum_{v\in(1/5)\mathbb Z^d}{\bf1}_{C}(u+v)
\]
is at most one.  Integration over the translated partition of
$\mathbb R^d$ gives
\[
 |T|=|C|=\int_D M(u)\,du\le |D|=5^{-d}.
\]
Only the indicator of the open set $C$ is integrated; no measurability
of $f$ has been used.

For sharpness, take $T=(0,1/5)^d$.  In each coordinate, both sides of
$ax+bz=(a+b)y\pmod{\mathbb Z^d}$ lie in the same open interval of length
$(a+b)/5\le1$.  Their difference is an integer of absolute value less
than one, so the carry is zero.  For any fixed $z_0\in\mathbb R^d$,
$f(x)=\lVert x-z_0\rVert_2^2$ then satisfies
\[
 af(x)+bf(z)-(a+b)f(y)=\frac{ab}{a+b}\lVert x-z\rVert_2^2.
\]
The minimum of $ab/(a+b)$ over $\mathcal W$ is $1/2$.
\end{proof}

\begin{proposition}[Classification for open convex supports]
\label{geo:open-classification}
For a convex set $T\subset[0,1)^d$ that is \emph{open in $\mathbb R^d$},
the following are equivalent:
\begin{enumerate}
 \item $T$ admits a real-valued potential satisfying
       \eqref{geo:admissibility} with a positive common margin.
 \item $T$ contains no pair of points whose difference is a nonzero vector
       of $(1/5)\mathbb Z^d$; equivalently, its fifth-lattice translates
       are pairwise disjoint.
 \item Every relation in \eqref{geo:admissibility} among points of $T$
       has zero integer carry.
\end{enumerate}
When these conditions hold, a quadratic potential suffices.
\end{proposition}

\begin{proof}
The argument with $C$ in Theorem~\ref{geo:convex-volume}, now with $C=T$,
proves (1)$\Rightarrow$(2).  To prove (2)$\Rightarrow$(3), put
$n=a+b\le5$ and $u=(ax+bz)/n\in T$.  A nonzero carry would give
$u-y=k/n$ for some nonzero $k\in\mathbb Z^d$.  Convexity also gives
\[
 y+\frac n5(u-y)=y+\frac k5\in T,
\]
contradicting (2).  If (3) holds, the quadratic identity in the preceding
proof proves (1).
\end{proof}

\begin{remark}[Boundary scope]\label{geo:boundary-scope}
Openness is needed for the equivalence in
Proposition~\ref{geo:open-classification}, not for the volume bound.
For example, $[0,1/5]^d$ admits the quadratic centered at
$(1/10,\ldots,1/10)$ but contains fifth-lattice boundary pairs.
For $a+b<5$ every carry is zero.  For $(a,b)=(2,3)$ a nonzero carry in
a coordinate forces both endpoints to be the same extreme endpoint of
$[0,1/5]$ and the center to be the other extreme.  That coordinate
contributes zero to both the quadratic gap and the endpoint distance.
All remaining coordinates satisfy the ordinary quadratic identity.
Thus the common margin $1/2$ is valid even though the packing condition fails.
\end{remark}

\section{An explicit nonconvex construction}\label{geo:construction}

\begin{theorem}[The rational witness]\label{geo:witness}
The nine open polygons and five affine pieces in
Appendix~\ref{geo:appendix-witness} define a measurable set $T\subset[0,1)^2$
and a bounded Borel function $f:T\to\mathbb R$ satisfying
\eqref{geo:admissibility} with
\[
 (c_{1,1},c_{1,2},c_{1,3},c_{2,3})
 =\left(\frac2{25},\frac3{25},\frac4{25},\frac15\right).
\]
Their exact area is
\[
\begin{aligned}
 |T|&=
 \frac{282918353529133263680930742057715446834281581186031}
 {6714294844437633789605602194146488205647271165952000}\\
 &\approx0.042136718759604834>\frac1{25}.
\end{aligned}
\]
In particular, the common-margin problem has a solution with $c=2/25$
and area exceeding the sharp convex-support ceiling.
\end{theorem}

The geometry consists of six main hosts with integer fold $0$ and three
remote hosts with integer fold $(6144,1536)$.  In physical coordinates the
remote translation is $(4/5,1/5)$.  Three strict halfspace cuts trim these
hosts; all data are given in Appendix~\ref{geo:appendix-witness}.
The potential uses a single convex function of the folded coordinate,
but need not be convex as a function of the physical coordinate.

For completeness, the following section explains why a finite rational
bank proves the inequalities for \emph{every} point of these open polygons.
It establishes the coverage and the meaning of each certificate, rather
than replacing the continuous problem by a sample of triples.

\begin{figure}[t]
\centering
\includegraphics[width=.96\textwidth]{figures/support.pdf}
\caption{The exact nonconvex support in physical coordinates. The panels use
separate coordinate ranges to show the main and remote components. All edges
and vertices are excluded. Appendix~\ref{geo:appendix-witness} gives every
rational cut and affine coefficient.}
\label{fig:support}
\end{figure}

\section{Continuous-domain certificate proof}\label{geo:certificates}

\subsection{Hosts, coordinates and all integer carries}

Let $P_r$ denote the open polygon in grid coordinates with lower and upper
box bounds $\ell_r,h_r\in\mathbb Z^2$, integer fold $F_r$, and listed
strict cuts $\nu\cdot\xi<\eta$.  Put $w_r=h_r-\ell_r$.
The physical support is $\bigcup_r G^{-1}P_r$, where $G=7680$ and $s=192$.
The bounding-box interiors are pairwise disjoint, so each support point
has a unique host.

Fix $(a,b)\in\mathcal W$, write $n=a+b$, and choose an \emph{ordered}
host triple $(r_x,r_y,r_z)$.  Abbreviate its bounds, widths and folds
by subscripts $x,y,z$.  Write
\[
 Gx=\ell_x+u,\qquad Gz=\ell_z+v,\qquad Gy=\ell_y+\omega.
\]
An integer carry $k\in\mathbb Z^2$ is equivalent to
\begin{equation}\label{geo:local-equation}
 \omega=\frac{au+bv-\tau}{n},\qquad
 \delta=a\ell_x+b\ell_z-n\ell_y,\qquad \tau=Gk-\delta .
\end{equation}

\begin{lemma}[Exhaustive carry intervals]\label{geo:carry-coverage}
The open bounding boxes admit the given ordered triple and carry precisely
when, for $i=1,2$,
\begin{equation}\label{geo:carry-bounds}
 \delta_i-nw_{y,i}<Gk_i<
 \delta_i+aw_{x,i}+bw_{z,i}.
\end{equation}
Consequently every triple from the cut polygons occurs in the finite list
obtained by taking all ordered host triples and all integers in these
strict intervals.
\end{lemma}

\begin{proof}
Before imposing cuts, the range of
$au_i+bv_i-n\omega_i$ on
$(0,w_{x,i})\times(0,w_{z,i})\times(0,w_{y,i})$
is exactly the open interval
$(-nw_{y,i},aw_{x,i}+bw_{z,i})$.
The two coordinates are independent, which proves the equivalence.
Adding cuts can only reduce the domains and cannot create a missing carry.
For an integer implementation the first and last possible values are
\[
 \left\lfloor\frac{\delta_i-nw_{y,i}}G\right\rfloor+1,\qquad
 \left\lfloor\frac{\delta_i+aw_{x,i}+bw_{z,i}-1}G\right\rfloor .
\]
The minus one is valid because every numerator and $G$ are integers.
\end{proof}

For each enumerated carry we use the \emph{closed} domain given by
$0\le u\le w_x$, $0\le v\le w_z$, $0\le\omega\le w_y$,
\eqref{geo:local-equation}, and all host cuts with $\le$ in place of $<$.
Every actual support triple belongs to this domain.  Some closed cut
intersections may be empty, or have no relative interior; they are retained
as proof obligations.  No numerical test for emptiness removes a case.
Proving an inequality on these larger closed domains does not add their
boundary points to the definition of $T$.

The list uses all host orderings and includes equal host indices.  The
local variables are not required to be distinct.  Thus repeated endpoints,
coincident triples and endpoint swaps are included.  In particular, when
$a\ne b$ the exchanged endpoint ordering is independently covered; no
symmetry of the potential is assumed.

\subsection{Affine pieces and the ordinary domains}

It is convenient to work in unnormalized folded grid coordinates.  Put
\[
 \widehat Q=\frac{I}{7500s^2},\qquad
 \widehat L_j(V)=A_j+\frac{B_j}{s}V_1+\frac{C_j}{s}V_2,\qquad
 g(V)=\max_j\widehat L_j(V).
\]
On host $r$ the potential is
$f(x)=(Gx-F_r)^{\mathsf T}\widehat Q(Gx-F_r)+g(Gx-F_r)$.

\begin{lemma}[Safe removal of dominated pieces]\label{geo:retained}
For a host $r$, retain precisely the affine pieces not dominated at all four
corners of its folded closed bounding box by another piece, with a strict
inequality at at least one corner.  Let their indices be $K_r$.
Then $g(V)=\max_{j\in K_r}\widehat L_j(V)$ throughout that box.
\end{lemma}

\begin{proof}
An affine function nonnegative at every corner of a rectangle is nonnegative
throughout the rectangle.  Thus corner domination is pointwise domination
there.  Strict componentwise domination of the four corner-value vectors
is an acyclic relation on the finite list of pieces.  Every discarded
piece therefore has a chain of dominators ending at a retained piece.
The maxima over the full and retained lists agree.  Identical corner-value
vectors are not removed by this rule.
\end{proof}

For a fixed domain put
\[
 V_x=\ell_x-F_x+u,\qquad
 V_z=\ell_z-F_z+v,\qquad
 V_y=\ell_y-F_y+\omega ,
\]
and define the folded displacement
\[
 D=Gk-aF_x-bF_z+nF_y=aV_x+bV_z-nV_y .
\]
A domain is called ordinary when $D=0$ and $F_x=F_z$.
For the two folds used here, $D=0$ itself implies $F_x=F_z$:
write each fold as $\epsilon_r(4G/5,G/5)$ with
$\epsilon_r\in\{0,1\}$.  If the endpoint folds differ, the numerator in
the second coordinate of
$D/G=k+(-a\epsilon_x-b\epsilon_z+n\epsilon_y)(4/5,1/5)$
is congruent modulo five to one of $\pm a,\pm b$, none divisible by five.

For each pair define the remainder matrix
\begin{equation}\label{geo:remainder}
 R_{a,b}=\frac{ab}{n}\widehat Q-\frac{c_{a,b}}{G^2}I .
\end{equation}
For the present data these matrices are
\begin{equation}\label{geo:remainders-explicit}
 R_{1,1}=\frac{2I}{75G^2},\quad
 R_{1,2}=\frac{I}{45G^2},\quad
 R_{1,3}=0,\quad
 R_{2,3}=\frac{7I}{125G^2},
\end{equation}
so all are positive semidefinite.
On an ordinary domain, convexity of $g$ and the quadratic identity give
\[
 af(x)+bf(z)-nf(y)
 \ge\frac{ab}{n}(V_x-V_z)^{\mathsf T}\widehat Q(V_x-V_z)
 \ge c_{a,b}\lVert x-z\rVert_2^2.
\]
Here $V_x-V_z=G(x-z)$ uses the equality of the \emph{endpoint} folds.
Zero folded displacement alone would not justify replacing a canonical
endpoint distance in a more general folding model.

\paragraph{An ordinary domain with a nonzero physical carry.}
The word ``ordinary'' describes the folded relation, not the physical
carry.  For a concrete example, take
\[
 Gx=Gz=(7644,2936)\in P_9,\qquad Gy=(1500,1400)\in P_3.
\]
Host $9$ is $(7500,7680)\times(2622,3072)$ and host $3$ is
$(192,1536)\times(0,1536)$; neither has a cut, and the displayed points
satisfy every bound strictly.  Their grid-coordinate difference is
the remote fold $(6144,1536)$.  Thus, for $(a,b)=(2,3)$,
\[
 2Gx+3Gz-5Gy=(4G,G),\qquad k=(4,1),
\]
whereas
\[
 V_x=V_y=V_z=(1500,1400),\qquad
 D=G(4,1)-5(6144,1536)=0.
\]
The endpoint folds agree, so this is an ordinary domain spanning distinct
hosts.  All three potential values coincide.  The original physical
endpoint distance is also zero, specifically because $x=z$; the center
is a different point.  The required inequality therefore reads $0\ge0$.

\subsection{A rational certificate for a nonordinary domain}

For a nonordinary domain, the certificate replaces the nonlinear terms
by linear inequalities.  Because the center maximum has a negative
coefficient, we prove a lower bound after substituting each retained
center plane in turn.  At each endpoint an auxiliary variable is required
to lie above every retained plane, and can equal their maximum at any
actual point.  The remaining positive semidefinite quadratic has affine
tangent lower bounds.  These constraints define a larger, linear feasible
set containing every actual triple with its exact auxiliary values.
An identity expressing the objective as a nonnegative constant plus a
nonnegative weighted sum of constraint slacks then proves the desired
bound throughout that set.

Fix an enumerated nonordinary domain and a center index $j\in K_{r_y}$.
Its required expression, with the center maximum replaced by this piece,
is obtained from
\begin{align}
 \Psi_j(u,v)={}&
 aV_x^{\mathsf T}\widehat QV_x+
 bV_z^{\mathsf T}\widehat QV_z-
 nV_y^{\mathsf T}\widehat QV_y-n\widehat L_j(V_y)\notag\\
 &-\frac{c_{a,b}}{G^2}
       \lVert\ell_x-\ell_z+u-v\rVert_2^2 .\label{geo:piece-polynomial}
\end{align}
The last term explicitly uses the original host positions, with no fold
subtracted.  Set $d=u-v$.  Direct expansion of the quadratic parts shows that
\begin{equation}\label{geo:affine-residual}
 \Psi_j(u,v)-d^{\mathsf T}R_{a,b}d
   =\beta+\ell_1u_1+\ell_2v_1+\ell_3u_2+\ell_4v_2
\end{equation}
is affine, even when $D\ne0$.  All its coefficients are rational and are
uniquely determined by the displayed data.

Introduce seven variables
\[
 r=(u_1,v_1,u_2,v_2,e_x,e_z,\theta)
\]
and the rational affine objective
\[
 P(r)=\beta+\ell_1u_1+\ell_2v_1+\ell_3u_2+\ell_4v_2
                 +ae_x+be_z+\theta .
\]
Besides the closed geometric constraints, impose
\[
 e_x\ge\widehat L_i(V_x)\quad(i\in K_{r_x}),\qquad
 e_z\ge\widehat L_i(V_z)\quad(i\in K_{r_z}).
\]
A certificate specifies finitely many rational vectors $q_\nu\in\mathbb Q^2$
and adds the tangent inequalities
\begin{equation}\label{geo:tangent}
 \theta\ge 2q_\nu^{\mathsf T}R_{a,b}d-q_\nu^{\mathsf T}R_{a,b}q_\nu .
\end{equation}
They hold when $\theta=d^{\mathsf T}R_{a,b}d$, because their differences are
$(d-q_\nu)^{\mathsf T}R_{a,b}(d-q_\nu)\ge0$.
Positive semidefiniteness, rather than positive definiteness, is sufficient;
for $(a,b)=(1,3)$ the tangent constraint is simply $\theta\ge0$.

Write all these linear inequalities as $A_i r\le b_i$.  If
$P(r)=\beta+p\cdot r$, a certificate consists of nonnegative rational
multipliers $\lambda_i$, only finitely many nonzero, such that
\begin{equation}\label{geo:dual-identity}
 p+\sum_i\lambda_i A_i=0,\qquad
 \gamma:=\beta-\sum_i\lambda_i b_i\ge0.
\end{equation}
Equivalently, it is the exact polynomial identity
\begin{equation}\label{geo:slack-identity}
 P(r)=\gamma+\sum_i\lambda_i(b_i-A_i r).
\end{equation}
Every term on the right is nonnegative on the linear feasible set.

\paragraph{One certificate written out.}
For example, the equation-margin bank contains the key
\[
 (2,3;\ 0,854;\ 192,0;\ 192,0;\ 384,5972;\ 4).
\]
The first pair gives the weights; the next three pairs are the lower-left
anchors of the hosts of $x,y,z$, namely hosts $1,3,3$; the next pair is
$\tau$; and the last entry is the zero-based index of center plane $5$.
Here $\delta=(-384,1708)$, so $k=(\tau+\delta)/G=(0,1)$.
All three folds are zero, giving $D=(0,G)\ne0$.
This domain actually contains strict support triples: one is
\[
 Gx=(100,1680),\qquad Gy=(340,36),\qquad Gz=(500,1500).
\]
Write $R=R_{2,3}=7I/(125G^2)$ and $q=(192,-854)$.
The record's four nonzero multipliers give the exact identity
\[
\begin{aligned}
 P(r)={}&\frac{74999999}{75000000000000}
       +\frac{2u_2+3v_2-5972}{90000}\\
       &+2\bigl(e_x-\widehat L_5(V_x)\bigr)
        +3\bigl(e_z-\widehat L_5(V_z)\bigr)\\
       &+\theta-2q^{\mathsf T}R(u-v)+q^{\mathsf T}Rq.
\end{aligned}
\]
The four slacks are, respectively, the center's lower bound in its second
coordinate, the two endpoint epigraph bounds for plane $5$, and the
tangent bound at $q$; their multipliers are $1/90000,2,3,1$.
At an actual lift the tangent slack is
$(u-v-q)^{\mathsf T}R(u-v-q)\ge0$.
Since $\ell_x-\ell_z=-q$, this also equals
$7\lVert Gx-Gz\rVert_2^2/(125G^2)$, retaining the original physical
endpoint difference.  The positive constant is the smallest $\gamma$
in the bank.  This record proves the obligation for center plane $5$;
the other retained center planes have their own records.

For any actual triple in this domain, choose
$e_x=g(V_x)$, $e_z=g(V_z)$ and $\theta=d^{\mathsf T}R_{a,b}d$.
Lemma~\ref{geo:retained} and \eqref{geo:tangent} make this a feasible lift.
Equations \eqref{geo:piece-polynomial}--\eqref{geo:slack-identity} give
\[
 af(x)+bf(z)-n\bigl(V_y^{\mathsf T}\widehat QV_y+
                              \widehat L_j(V_y)\bigr)
       -c_{a,b}\lVert x-z\rVert_2^2\ge0.
\]
At least one retained center piece attains $g(V_y)$, including at a tie.
Checking every $j\in K_{r_y}$ therefore proves
\eqref{geo:admissibility}.  No active-region approximation is made.

\paragraph{Unambiguous row reconstruction.}
The bank identifies a host by its lower-left anchor, which is unique in the
table.  Its key stores $(a,b)$, the three anchors in the order $x,y,z$,
the two coordinates of $\tau$, and the center-piece index.
Thus the integer carry is encoded by $\tau$, with
$k=(\tau+\delta)/G$ recovered from \eqref{geo:local-equation}.
For clarity, the accompanying bank uses the following row order, with
zero-based row indices.  First, for coordinate $i=1,2$, come the lower and
upper bounds for $u_i$, then those for $v_i$.  Next come the center lower and
upper bounds for each coordinate, written as
$-au_i-bv_i\le-\tau_i$ and
$au_i+bv_i\le\tau_i+nw_{y,i}$.
The listed cuts follow in the order endpoint $x$, endpoint $z$, center $y$;
a center cut is multiplied by $n$ and becomes
\[
 \nu\cdot(au+bv)\le n(\eta-\nu\cdot\ell_y)+\nu\cdot\tau .
\]
Then come the endpoint epigraph rows, first $x$ and then $z$, with retained
indices increasing.  Last come the tangent rows in their recorded order.
The bank's affine-piece indices are also zero-based; they are one less than
the indices in Appendix~\ref{geo:appendix-witness}.
Thus all rows and their rational constants are determined independently
of the numerical procedure that found the multipliers.

\begin{proposition}[Finite proof of the universal inequalities]
\label{geo:certificate-coverage}
For the data of Appendix~\ref{geo:appendix-witness}, the exhaustive list contains
$613$ ordered bounding-box domains before cuts are imposed, of which $358$
are ordinary. For the remaining $255$ bounding-box domains, the equation-margin
bank contains exactly the $945$ required retained-center-piece certificates.
These are not counts of the nonempty cut domains: every enumerated closed
cut intersection remains a proof obligation, including those that are empty.
Every certificate satisfies \eqref{geo:dual-identity} over the rationals.
Consequently \eqref{geo:admissibility} holds for every required triple.
\end{proposition}

\begin{proof}
The carry bounds \eqref{geo:carry-bounds} and the corner comparisons in
Lemma~\ref{geo:retained} are finite rational calculations.
Their pairwise counts are displayed in Table~\ref{geo:coverage-counts}.
For each nonordinary domain the required key consists of its pair, ordered
host triple, integer carry, and retained center index.  The bank has precisely
this key set: missing, extra and duplicate keys are rejected.
Expanding \eqref{geo:piece-polynomial} reconstructs each objective; the
listed geometric, epigraph and tangent rows reconstruct every $A_i,b_i$.
The recorded multipliers are positive on their sparse support and satisfy
\eqref{geo:dual-identity} exactly.  The smallest recorded $\gamma$ is
$74999999/75000000000000>0$.
These assertions are finite integer and rational identities, with the
complete bank supplied alongside the data.

For any actual ordered triple, Lemma~\ref{geo:carry-coverage} provides its
enumerated domain.  If it is ordinary, the quadratic/Jensen argument applies.
Otherwise the preceding feasible-lift argument proves its inequality.
This exhausts all triples, irrespective of whether other enumerated closed
cut intersections are empty.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geo:witness}]
The data give nine nonempty bounded open polygons with disjoint
bounding-box interiors, all contained in the canonical square.
Each polygon is Borel.  On the closure of each host, the folded-coordinate
formula is the maximum of finitely many continuous functions plus a
quadratic, hence is continuous and bounded.  Its restriction to the finite
disjoint union $T$ is therefore bounded and Borel.  No value on an omitted
edge or vertex is required.

The margins follow from Proposition~\ref{geo:certificate-coverage}.
For the area, intersect each closed rational box with its listed closed
halfspaces, list the resulting rational vertices in boundary order, and
apply the shoelace formula.  Summing the nine areas and dividing by $G^2$
gives \eqref{geo:exact-area}.  Omitting the finitely many boundary segments
does not change this area.  The resulting rational number exceeds $1/25$.
\end{proof}

\begin{remark}[What the finite computation establishes]
\label{geo:computational-scope}
The construction depends on exact rational data, complete key-set
enumeration and the identities \eqref{geo:dual-identity}, not on a solver's
feasibility flag or a finite sample of points.  A separate bank also verifies
the same witness at the common margin $2/25$ for all four pairs.
The equation-specific bank proves the stronger stated margins.
No assertion is made about optimal area among nonconvex supports or optimal
potentials; the convex barrier concerns the precise support/potential model
in \eqref{geo:admissibility}.
\end{remark}

%% file: sections/transfer_sections.tex
\section{Tensorization and passage to the integers}
\label{sec:variance-transfer}

Throughout this section,
\[
 \mathcal W=\{(1,1),(1,2),(1,3),(2,3)\},
\]
and $R_{\mathcal W}(N)$ is the largest size of a subset of $\{1,\ldots,N\}$
containing no nonconstant ordered solution of
$ax+bz=(a+b)y$ for any $(a,b)\in\mathcal W$.
Thus all four equations are forbidden separately.
Let $T\subset[0,1)^2$ be a measurable set of area $\alpha>0$, and let
$f:T\to\mathbb R$ be bounded and Borel measurable.  Suppose that positive
numbers $c_{a,b}$ satisfy
\begin{equation}
\label{eq:transfer-hypothesis}
 ax+bz=(a+b)y\pmod{\mathbb Z^2}
 \quad\Longrightarrow\quad
 af(x)+bf(z)-(a+b)f(y)\ge c_{a,b}\|x-z\|^2
\end{equation}
for every ordered triple $x,y,z\in T$, including repeated points.
The norm in \eqref{eq:transfer-hypothesis} is the Euclidean norm of the
canonical representatives in $[0,1)^2$.
Put
\begin{equation}
\label{eq:transfer-normalization}
 \kappa=\min_{(a,b)\in\mathcal W}\frac{c_{a,b}}{a+b},\qquad
 \sigma^2=\operatorname{Var}_T(f),\qquad
 J_* = \frac{\sigma^2}{25\kappa^2},
\end{equation}
where the variance uses uniform probability measure on $T$.
The quantity $5\kappa$ is a transfer normalization, rather than an
additional common margin.  If only a common margin $c$ is known, one may
set every $c_{a,b}=c$, obtaining $\kappa=c/5$ and $J_*=\sigma^2/c^2$.

\subsection{A variance bound for potential windows}

We use the following standard concentration inequality
\cite[Corollary~2.2 and the accompanying remark]{BobkovChistyakov2015}.  The short proof records the endpoint
convention needed below and requires no log-concavity.

\begin{lemma}[Variance-to-window inequality]
\label{lem:variance-window}
If $Z$ is a real random variable with finite variance $s^2$, then for every
$w>0$,
\begin{equation}
\label{eq:variance-window}
 \sup_{t\in\mathbb R}\mathbb P\{Z\in[t,t+w)\}
 \ge \frac{w}{\sqrt{w^2+12s^2}}.
\end{equation}
\end{lemma}

\begin{proof}
Let $Q$ be the supremum on the left, and let $U$ be independent and uniform
on $[-w/2,w/2]$.  The convolution $Y=Z+U$ has a density bounded almost
everywhere by $M=Q/w$, and
$\operatorname{Var}(Y)=s^2+w^2/12$.
Possible atoms of $Z$ affect the endpoint convention only on a null set of
density arguments.  For $a=\mathbb EY$ and $r\ge0$,
$\mathbb P(|Y-a|\le r)\le2Mr$.  Consequently,
\[
 \operatorname{Var}(Y)
 =\int_0^\infty 2r\,\mathbb P(|Y-a|>r)\,dr
 \ge\int_0^{1/(2M)}2r(1-2Mr)\,dr
 =\frac1{12M^2}.
\]
Substituting $M=Q/w$ and rearranging proves
\eqref{eq:variance-window}.  The supremum need not be attained.
\end{proof}

\subsection{Separated torus orbits and the exact dimension bound}

Write $\mathbb T^d=\mathbb R^d/\mathbb Z^d$, with normalized Haar measure
$\mu_d$ and distance
\[
 d_{\mathbb T}(u,v)=\min_{k\in\mathbb Z^d}\|\widetilde u-\widetilde v-k\|.
\]
Here $\widetilde u,\widetilde v$ are any lifts.  In particular, this distance
is no larger than the Euclidean distance between canonical representatives.

\begin{lemma}[A separated slope]
\label{lem:separated-slope}
For integers $N\ge2$ and $m\ge1$, define
\begin{equation}
\label{eq:transfer-radius}
 \rho^2=\frac{(m!)^{1/m}}{\pi N^{1/m}}.
\end{equation}
There exists $v\in\mathbb T^{2m}$ such that
$d_{\mathbb T}(dv,0)\ge\rho$ whenever $1\le |d|\le N-1$.
\end{lemma}

\begin{proof}
Let $B_\rho$ be the open Euclidean ball in $\mathbb R^{2m}$ and let
$B_\rho^{\mathbb T}$ denote its image in the torus.  Integration over a
fundamental cube gives
\[
 \mu_{2m}(B_\rho^{\mathbb T})
 \le\int_{[0,1)^{2m}}\sum_{k\in\mathbb Z^{2m}}
       1_{B_\rho}(x+k)\,dx
 =|B_\rho|
 =\frac{\pi^m\rho^{2m}}{m!}=\frac1N.
\]
The projection estimate does not require the ball to fit inside a fundamental
cube.  The ball-volume formula follows, for example, by evaluating the
Gaussian integral in Cartesian and radial coordinates:
$\pi^m=m!\,|B_1|$.

If $v$ is Haar uniform, then $dv$ is Haar uniform for every positive integer
$d$: partitioning $[0,1)^{2m}$ into $d^{2m}$ congruent cubes and changing
variables proves this directly.  The union bound therefore gives
\[
 \mathbb P\bigl\{d_{\mathbb T}(dv,0)<\rho
       \text{ for some }1\le d\le N-1\bigr\}
 \le\frac{N-1}{N}<1.
\]
Choose a slope outside this exceptional set.  Negative multiples have the
same distances, completing the proof.
\end{proof}

\begin{theorem}[Exact tensor transfer]
\label{thm:exact-tensor-transfer}
Under \eqref{eq:transfer-hypothesis}, for every pair of integers $N\ge2$
and $m\ge1$,
\begin{equation}
\label{eq:exact-tensor-transfer}
 R_{\mathcal W}(N)\ge
 \frac{N\alpha^m}
 {\sqrt{1+\displaystyle
       \frac{300\pi^2J_*mN^{2/m}}{(m!)^{2/m}}}}.
\end{equation}
As $R_{\mathcal W}(N)$ is an integer, the right-hand side may also be rounded upward
to its ceiling.
\end{theorem}

\begin{proof}
On $T^m\subset[0,1)^{2m}$ define
$F(X)=\sum_{i=1}^m f(X_i)$.
Under uniform probability measure on $T^m$, the blocks are independent, so
$\operatorname{Var}(F)=m\sigma^2$.  Take $\rho$ from
\eqref{eq:transfer-radius} and put $w=\kappa\rho^2$.
The measurable slices
\[
 S_t=\{X\in T^m:t\le F(X)<t+w\}
\]
satisfy, by Lemma~\ref{lem:variance-window},
\begin{equation}
\label{eq:slice-measure}
 \sup_t\mu_{2m}(S_t)
 \ge\frac{\alpha^m}{\sqrt{1+12m\sigma^2/(\kappa^2\rho^4)}}
 =\frac{\alpha^m}{\sqrt{1+300mJ_*/\rho^4}}.
\end{equation}
For any $X,Y,Z\in S_t$ satisfying one of the ordered torus equations,
tensorizing \eqref{eq:transfer-hypothesis}, including any blocks with
coincident points, gives
\begin{align*}
 c_{a,b}\|X-Z\|^2
 &\le aF(X)+bF(Z)-(a+b)F(Y)\\
 &<(a+b)w=(a+b)\kappa\rho^2
 \le c_{a,b}\rho^2.
\end{align*}
Thus $d_{\mathbb T}(X,Z)<\rho$.
The strict inequality comes from the half-open window.  The tensor inequality
uses the sum of the squared physical block differences; no fold or torus
minimization is substituted into the hypothesis.

Fix a slope $v$ from Lemma~\ref{lem:separated-slope}.  For a Haar-random
intercept $u\in\mathbb T^{2m}$, let
\[
 A_{u,t}=\{n\in\{1,\ldots,N\}:u+nv\in S_t\}.
\]
Translation invariance gives
\[
 \int_{\mathbb T^{2m}}|A_{u,t}|\,d\mu_{2m}(u)=N\mu_{2m}(S_t).
\]
Hence some intercept has $|A_{u,t}|\ge N\mu_{2m}(S_t)$.
Every intercept produces a set avoiding the four integer equations.
Indeed, if $an_1+bn_3=(a+b)n_2$, the images satisfy the corresponding torus
congruence because the coefficients sum to zero.
A nonconstant integer solution has $n_1\ne n_3$, since $a+b>0$.
Its endpoint difference has absolute value in $\{1,\ldots,N-1\}$, so the
chosen slope gives endpoint distance at least $\rho$, contradicting the
slice inequality.  This argument covers both endpoint orders and does not
assume that the three torus points are distinct.

It follows that $R_{\mathcal W}(N)\ge N\mu_{2m}(S_t)$ for every $t$.
Taking the numerical supremum and using \eqref{eq:slice-measure} proves
\eqref{eq:exact-tensor-transfer}, whether or not an optimal window is
attained.  Any reduction of an integer equation to one of the four primitive
forms is made in $\mathbb Z$ before this pullback; no division of a torus
congruence is used.
\end{proof}

\subsection{An explicit bound valid for every \texorpdfstring{$N$}{N}}

\begin{theorem}[Uniform logarithmic prefactor]
\label{thm:explicit-all-N}
Suppose additionally that
\[
 \frac1{32}\le\alpha\le\frac18,
 \qquad J_*\ge\frac1{80000}.
\]
Set $L=\log(1/\alpha)$, $\varepsilon=5-2\sqrt6$, and
\begin{equation}
\label{eq:explicit-A}
 A(\alpha,J_*)=
 \frac{(2/3)^{1/4}\alpha^{\varepsilon}}
 {\sqrt{300\pi^2e^2J_*+2\alpha^2}\,L^{1/4}}.
\end{equation}
Then for every integer $N\ge2$,
\begin{equation}
\label{eq:explicit-all-N}
 R_{\mathcal W}(N)\ge A(\alpha,J_*)\,N(\log N)^{1/4}
             \exp\!\bigl(-2\sqrt{L\log N}\bigr).
\end{equation}
All logarithms in these formulas are natural.
\end{theorem}

\begin{proof}
Write $C=300\pi^2e^2$ and $t=\sqrt{\log N/L}$.
Choose a positive integer $m$ minimizing $m+t^2/m$; a minimizer exists,
and comparison with $m+1$, and with $m-1$ when $m\ge2$, gives
\begin{equation}
\label{eq:integer-minimizer-interval}
 m(m-1)\le t^2\le m(m+1).
\end{equation}
Either minimizer is allowed at a tie.
First assume $m\ge2$.  The elementary estimate
\[
 \log(m!)\ge\int_1^m\log x\,dx=m\log m-m+1
\]
implies $(m!)^{1/m}\ge m/e$.
Put $u=N^{2/m}/m$.  From \eqref{eq:integer-minimizer-interval},
\[
 u\ge\frac{\alpha^{-2(m-1)}}m\ge\frac1{2\alpha^2}.
\]
For the second inequality, the successive ratio of the middle expression
is $\alpha^{-2}m/(m+1)>1$ for $m\ge2$ and $\alpha\le1/8$.
Theorem~\ref{thm:exact-tensor-transfer} now yields
\begin{align}
 R_{\mathcal W}(N)
 &\ge\frac{N\alpha^mN^{-1/m}\sqrt m}{\sqrt{CJ_*+1/u}}\notag\\
 &\ge\frac{N e^{-2\sqrt{L\log N}}\sqrt t}
              {\sqrt{CJ_*+2\alpha^2}}\,
       \Phi_m(t),
 \qquad
 \Phi_m(t)=\sqrt{\frac mt}
       \exp\!\left(-L\frac{(m-t)^2}{m}\right).
\label{eq:rounding-factor}
\end{align}
Here we used the exact identity
$mL+(\log N)/m=2\sqrt{L\log N}+L(m-t)^2/m$.

On the interval in \eqref{eq:integer-minimizer-interval},
\[
 (\log\Phi_m)''(t)=\frac1{2t^2}-\frac{2L}{m}<0,
\]
since $L\ge\log8$.  Its minimum is therefore at an endpoint.
The lower and upper endpoint values are
\[
 \left(\frac m{m-1}\right)^{1/4}
       \alpha^{(\sqrt m-\sqrt{m-1})^2},
 \qquad
 \left(\frac m{m+1}\right)^{1/4}
       \alpha^{(\sqrt{m+1}-\sqrt m)^2}.
\]
The upper value is at least $(2/3)^{1/4}\alpha^\varepsilon$ for every
$m\ge2$, and the lower value has the same bound for $m\ge3$.
For the remaining lower endpoint $m=2$, let $\delta=3-2\sqrt2$.
Its ratio to the desired lower bound is
$3^{1/4}\alpha^{\delta-\varepsilon}$, which exceeds one because
\[
 4L(\delta-\varepsilon)
 \le20\log2\,(\delta-\varepsilon)
 <\tfrac32\log2<\log3.
\]
The radical estimate $\delta-\varepsilon<3/40$ follows, for instance,
from $\sqrt2>707/500$ and $\sqrt6<49/20$, which give the stronger bound
$\delta-\varepsilon<9/125$.
Thus $\Phi_m(t)\ge(2/3)^{1/4}\alpha^\varepsilon$ in
\eqref{eq:rounding-factor}.  Since $\sqrt t=(\log N/L)^{1/4}$,
this proves \eqref{eq:explicit-all-N} when $m\ge2$.

If $m=1$, then $\log N\le2L$ and hence
$N e^{-2\sqrt{L\log N}}\le1$, while $\sqrt t\le2^{1/4}$.
We have $\varepsilon>1/12$, $\alpha^\varepsilon\le2^{-1/4}$, and
$CJ_*>1/4$; the last assertion follows from $\pi>31/10$, $e>27/10$,
and $J_*\ge1/80000$.
Consequently the proposed right-hand side of \eqref{eq:explicit-all-N}
is at most $2(2/3)^{1/4}<2$.
The set $\{1,N\}$ avoids every nonconstant equation in $\mathcal W$: with distinct
endpoints, its weighted mean lies strictly between them.
Therefore $R_{\mathcal W}(N)\ge2$, proving the remaining cases.
\end{proof}

The factor $(\log N)^{1/4}$ has precedent for ordinary three-term
progression-free sets in Elkin's improvement and the torus treatment of
Green and Wolf \cite{Elkin2008,GreenWolf2008}.
Here it results from the variance window and the factor $\sqrt m$ at
$m$ of order $\sqrt{\log N}$; the statement concerns all four equations
in $\mathcal W$.

\subsection{The certified witness and the square comparison}

For the witness constructed above, the exact area is
\[
 \alpha_0=
 \frac{282918353529133263680930742057715446834281581186031}
 {6714294844437633789605602194146488205647271165952000},
 \qquad \kappa_0=\frac1{25}.
\]
Exact polynomial integration on its rational affine-active cells gives
\begin{equation}
\label{eq:witness-J-short-bound}
 760<J_{*,0}<760.671316563756.
\end{equation}
The full rational variance, its independent recomputation, and the four
separately certified margins are included in the verification supplement.
They meet the hypotheses of Theorem~\ref{thm:explicit-all-N}.

\begin{corollary}[Numerical integer bound]
\label{cor:numerical-all-N}
For every integer $N\ge2$,
\begin{equation}
\label{eq:numerical-all-N}
 R_{\mathcal W}(N)\ge
 0.000120581259689351\,N(\log N)^{1/4}
 \exp\!\left(-3.559121093111795744\sqrt{\log N}\right).
\end{equation}
\end{corollary}

\begin{proof}
The function $A(\alpha,J)$ decreases with $J$.
Using the exact rational $\alpha_0$ and the rational upper bound in
\eqref{eq:witness-J-short-bound}, outward interval evaluation gives
\begin{align*}
 A(\alpha_0,760.671316563756)
 &\in[0.0001205812596893510209,\,
       0.0001205812596893510210],\\
 2\sqrt{\log(1/\alpha_0)}
 &\in[3.55912109311179574378,\,
       3.55912109311179574379].
\end{align*}
Thus the prefactor in \eqref{eq:numerical-all-N} is rounded downward
and the exponent coefficient upward.  The claim follows from
Theorem~\ref{thm:explicit-all-N}.
\end{proof}

\paragraph{Analytic proof and numerical certificate.}
Theorems~\ref{thm:exact-tensor-transfer} and~\ref{thm:explicit-all-N}
are analytic statements proved above; their validity does not depend on a
numerical search.  Only the final substitution uses the witness's exact
rational moments and certified elementary-function intervals.
These intervals use the alternating Machin series for $\pi$, the positive
Taylor series for $e$ and $\exp$, and
$\log x=2\sum_{j\ge0}u^{2j+1}/(2j+1)$ with
$u=(x-1)/(x+1)$ after reduction to $1\le x\le2$.
The tails are bounded by geometric majorants, and square roots by integer
bracketing.  All endpoints and arithmetic are rational.  The supplementary
replay checks both the moment binding and the directions of rounding.

For comparison, take
\[
 T_\square=(0,1/5)^2,
 \qquad f_\square(x)=\left\|x-(1/10,1/10)\right\|^2.
\]
Every modular equation with weights in $\mathcal W$ is an ordinary equality on this
square: each coordinate of $ax+bz-(a+b)y$ lies in $(-1,1)$.
The quadratic identity then gives the exact margins
$c_{a,b}=ab/(a+b)$, and hence
\[
 \alpha_\square=\frac1{25},\qquad
 \kappa_\square=\min_{(a,b)\in\mathcal W}\frac{ab}{(a+b)^2}
               =\frac3{16}.
\]
For a uniform variable on $[-p/2,p/2]$, the variance of its square is
$p^4/180$.  Independence of the two coordinates therefore gives
\[
 \operatorname{Var}_{T_\square}(f_\square)=\frac1{56250},
 \qquad
 J_{*,\square}=\frac{1/56250}{(15/16)^2}
              =\frac{128}{6328125}.
\]
In particular, the square's common margin $1/2$ and its transfer
normalization $15/16$ must be distinguished.
Its exponent coefficient is $2\sqrt{\log25}=2\sqrt{2\log5}$.
Since $\alpha_0>1/25$, the new witness has a strictly smaller exponent
coefficient, but its much larger variance entails a smaller prefactor.

To quantify this tradeoff, let
$A_0=A(\alpha_0,J_{*,0})$, $A_\square=A(1/25,128/6328125)$,
$\beta_0=2\sqrt{\log(1/\alpha_0)}$, and
$\beta_\square=2\sqrt{\log25}$.
Here $A_\square\approx0.729950654655023252>A_0$.
Comparing the two parameter-dependent bounds in
\eqref{eq:explicit-all-N}, before the final conservative rounding, gives
the crossing
\[
 \log_{10}N_{\mathrm{cross}}
 =\frac1{\log10}
   \left(\frac{\log(A_\square/A_0)}
                    {\beta_\square-\beta_0}\right)^2
 \in[38829.156909236054,\,38829.156909236055].
\]
This comparison uses the exact witness variance. Corollary~5.5 uses its outward upper bound. This is the scale of $\log_{10}N$.  Below this crossing the square gives
the larger of these two explicit formulas; above it the nonconvex witness
does.  The comparison uses only these two corollaries and does not optimize
\eqref{eq:exact-tensor-transfer} over the integer dimension or assert an
optimal value of $R_{\mathcal W}(N)$.

%% file: sections/reviewed_extensions.tex
\section{Effective bounds for ten profiles}\label{sec:effective}
The transfer in Section~\ref{sec:variance-transfer} rewards a support of large area and a potential of small variance. The two objectives select different profiles as $N$ varies. Here we use the centered square and nine polygonal profiles listed with their exact data in the supplement (\path{round3/final/variance_manifest.json}). For profile $i$, write $\alpha_i$ for its area, $\sigma_i^2$ for the variance under uniform area measure and $\kappa_i=\min c_{a,b}/(a+b)$. Set
\[
 x=\log N,\qquad L_i=\log(1/\alpha_i),\quad
 J_i=\sigma_i^2/(25\kappa_i^2),
 \]
\[
A_i=(5\pi e\sqrt{2\pi J_i}\,L_i^{1/4})^{-1},\quad
 H_i=A_iNx^{1/4}e^{-2\sqrt{L_ix}}.
\]
\begin{theorem}\label{thm:catalog}
For $x\ge392000$, $R_{\W}(N)\ge F(N):=(19/20)\max_i H_i$.
For the centered square the corresponding bound already holds at $x\ge73125/4$.
For the profile $g$ identified as \texttt{geom\_low\_v\_16}, $R_{\W}(N)\ge(5/8)H_g$ for $x\ge200000$.
\end{theorem}
\paragraph{Proof.}
Let $Y$ be the centered, variance-one value of the potential at a uniform support point. For $m$ independent copies put $S_m=m^{-1/2}\sum_jY_j$.
The torus pullback needs a window of width $\delta=\kappa_i\rho^2/(\sigma_i\sqrt m)$,
where $\rho^2=(m!)^{1/m}/(\pi N^{1/m})$. As $N$ grows this width can be very small. A bound on distribution functions with fixed additive error would lose control of the mass in the window. Instead integrate the Fourier inversion formula across it: the mass divided by $\delta$ is the integral of
$\operatorname{Re}\bigl[(\mathbb E e^{itY/\sqrt m})^m\bigr]\operatorname{sinc}(t\delta/2)/(2\pi)$, with $\operatorname{sinc}(u)=\sin(u)/u$ and value one at zero.

For each polygonal profile two polynomial integrations on the active cells give $\mathbb E Y^4\le14$. A density bound gives square integrability of the characteristic function. An explicit component of the distribution bounds its modulus away from one for $|t|/\sqrt m\ge4/5$. On $|t|/\sqrt m\le1/3$, the fourth-moment bound controls the error from replacing the integrand by its Gaussian approximation. On the intermediate band the modulus is at most $e^{-56/1875}$. These estimates give
\[
 \Pr(-\delta/2\le S_m<\delta/2)\ge (381/1000)\delta
 \quad (m\ge350,\quad 0<\delta\le m^{-1/2}).
\]
The full inversion estimate, its profile-specific constants, and the monotonicity checks extending the endpoint calculation to every $m\ge350$ are in \path{round6/effective/EFFECTIVE_CATALOG.md}, equations (12)--(21).

For each of the nine polygonal profiles choose $m=\lfloor t+1/2\rfloor$, $t=\sqrt{x/L_i}$. Since $3<L_i<16/5$ for these profiles, $x\ge392000$ ensures $m\ge350$. The areas and variances in the manifest and the margins in \path{round6/effective/EFFECTIVE_CATALOG.md} give $\kappa_i/(\pi\sigma_i)<1$, so $\delta<\sqrt m e^{-x/m}\le m^{-1/2}$. Substitution in the pullback and $m!\ge(m/e)^m$ give the coefficient relative to $H_i$ as at least
\[
 (381/1000)\sqrt{2\pi}\sqrt{m/t}\exp[-L_i(m-t)^2/m]
 \ \ge\ \frac{20818358541}{21875000000}>\frac{19}{20}.
\]
Here the rounding loss follows from $|m-t|\le1/2$. The square uses its separate window estimate at $m\ge75$. The profile $g$ admits a sharper low-dimension Fourier estimate at $m\ge250$; the same rounding argument gives $5/8$. The square calculation is in Section 6 of \path{round6/effective/EFFECTIVE_CATALOG.md} and the calculation for $g$ is in \path{round6/effective/EARLY_EFFECTIVE_BRIDGE.md}.\hfill$\square$

\paragraph{What the comparisons cover.}
Let $E_5$ be the maximum of the ten earlier all-$N$ variance formulas and the two earlier effective formulas (maximal area and centered square), each used within its proved range. On $200000\le x\le392000$, $(5/8)H_g>(13/10)E_5$.
On $392000\le x\le5000000$, $F>(6/5)E_5$.
Thus the gain exceeds $20\%$ throughout the joined interval. Within each validity interval log ratios are affine in $\sqrt x$ after common factors cancel, so endpoint and crossing inequalities suffice. A separate estimate bounds the rounding loss for every integer dimension: from $x\ge392000$, $F$ exceeds each earlier exact-dimension variance formula by a factor greater than $32/25$ across all ten profiles, before integer ceilings. The proof for unbounded dimension is in Section 8 of the catalog proof. All these ratios compare explicit lower bounds for $R_{\W}(N)$.

\section{Measurable replacements and a separated rectangle}
Write $S_0$ for the nine-host support and $\alpha_0=|S_0|$. In the next theorem use grid units, so the displayed regions are divided by $G=7680$ in each coordinate.
\begin{theorem}\label{thm:replacement}
Let $T\subset S_0\cup U$ be measurable and admit a finite real potential satisfying the four ordered inequalities with positive margins. Deletions from $S_0$ are unrestricted.
\begin{enumerate}
\item For $U=((0,64)^2\cup(64,128)^2\cup((0,128)\times(128,192)))/G$, one has $|T|\le\alpha_0$.
\item The same bound holds for $U=(P\cup((0,64)\times(0,32)))/G$, where $P$ is given by $32<X<128$, $Y<512$ and $913348491 X+999963839 Y>137331707592$.
\item For $U=((0,128)\times(0,192))/G$, put $D=S_0\setminus T$. Then \[ |T|\le\alpha_0+\frac{927827281}{28800000000000}-\frac{|D|}{10^9}<\frac{17}{400}. \]
\end{enumerate}
\end{theorem}
\begin{proof}
Put $D=S_0\setminus T$. A translated finite obstruction with new point $a$ on a tile $Q$ and old points $a+d_j$ forces at least one $a+d_j\in D$ whenever $a\in T\cap Q$. Integrating this covering by measurable translates gives
$|T\cap Q|\le\sum_j |D\cap(Q+d_j)|$. No evaluation of a measurable integral of the potential is required. In the first region, 41 such obstructions have weights in sixths summing to one on each new tile. Their total weighted multiplicity $m(z)$ on each old cell is at most one. Summation gives $|T\cap U|\le\int_D m(z)\,dz$. Off the saturated cells $Z=\{m=1\}$, $m\le5/6$, hence $|T|\le\alpha_0-|D\setminus Z|/6$. Exact tile weights and translation checks appear in \path{round6/packing/COMPACT_FOUR_TILE_THEOREM.md}.

For the second region three obstructions have disjoint old images up to boundaries of measure zero. The strip seam $X=32$ is null. The area bound includes the seam; the pointwise exclusion with the seed retained covers the two open strip squares and the open trapezoid. See the corrected trapezoid-and-strip proof in the supplement.
For the last region use the 215 weighted banks in the supplement,
\path{round8/capacity/ENLARGED_CAPACITY_CERTIFICATE.json}.
Each has one new point in a phase square $Q_t$ and old points at fixed offsets.
At a finite maximum, a distinct-endpoint row is impossible; a repeated row propagates the maximum to its endpoint. Starting from every point of each bank, a possibly empty chain of repeated rows leads to the center of a distinct-endpoint row. This applies in particular to whichever point attains the maximum.
For every real phase in the open square the translated old points lie strictly inside their seed hosts: each affine slack is nonnegative at all four corners and positive at some corner. Translation preserves the carry and physical endpoint distance.

Let $s_t$ be the sum of the bank weights on tile $t$, $c_t=\min(1,s_t)$, and $m$ the weighted multiplicity of translated old-image squares, counting every occurrence. Summing the measurable covers above yields
\[
 \sum_t c_t |T\cap Q_t|\le \int_D m.
\]
The 24 phase squares partition $U$ up to null seams. The 7,722 old-image occurrences occupy 1,458 aligned cells; exact addition gives $m\le 1-10^{-9}$ and $\sum_t c_t=11072172719/500000000$. Every phase square has area $1/57600$. Consequently
\[
 |T|-\alpha_0\le
 \frac{24-\sum_t c_t}{57600}-10^{-9}|D|
 =\frac{927827281}{28800000000000}-10^{-9}|D|.
\]
Only indicators of measurable sets enter the cover argument. For historical comparison outside the numbered Lean claim, the previous 194-bank certificate gives the separate allowance $791/19200000-|D|/10000$. Version 3 gave $529857673/14400000000000$ at the same discount $10^{-9}|D|$. The decrease at every deletion size is exactly $26377613/5760000000000$, about $12.45\%$ of the version 3 allowance.
\end{proof}

\begin{theorem}\label{thm:foot}
In physical coordinates put $h=1/40$, $p=1/5$, $\ell=427/3840$. Retain the core $C=(h,p)\times(0,p)$ and stem $L=(0,h)\times(\ell,p+h)$. For every real $0<w<h$, adjoin $P_w=(0,w)\times(0,h)$. With $M=1+17/(50(h-w)^2)$, use $Mx^2+y^2$ on $C\cup L$ and $Mx^2+(y+p)^2$ on $P_w$. This potential satisfies the original four margins with canonical physical endpoint distances.
\end{theorem}
\begin{proof}
The horizontal integer carry is zero because the horizontal range is $(0,p)$ and $a+b\le5$. Enlarge the foot temporarily to width $h$ to enumerate a superset of all vertical carries and host triples. For coordinate intervals $(l_j,u_j)$ a carry $k$ is possible precisely when $a l_X+b l_Z-(a+b)u_Y<k<a u_X+b u_Z-(a+b)l_Y$. Applying both coordinate tests gives 62 ordered cases, including repetitions. In 32 the shifted center is the weighted mean with equal endpoint shifts, so the quadratic identity suffices. In 18 a single positive endpoint shift adds a nonnegative term; in two a positive old carry lowers the center and increases the defect.

In the remaining ten cases one endpoint lies in the foot and the other in the core. Write $r=ab/(a+b)$, $c=c_{a,b}$, let $t$ be the core endpoint weight, and $v$ its height. After subtracting the required squared-distance margin the residual is
$(rM-c)(\Delta x)^2+(r-c)(\Delta y)^2-tp(2v+p)$.
The ordinary weighted mean height is below $h$, hence $tv<(a+b)h$, giving $tp(2v+p)<10ph+3p^2=17/100$. The horizontal separation exceeds $h-w$, and $rM-c\ge3/10+17/(100(h-w)^2)$. These inequalities give a positive residual at every real width in the open interval. The four classes and their expansions are recorded in \path{round6/root/SEPARATED_FOOT_CONSTRUCTION.md}.
\end{proof}
At $w=h$ the inherited seam theorem rules out a finite potential on these three hosts. Here is the boundary result used twice in its proof. A bounded convex function on the interior of a closed rectangle with nonempty interior extends uniquely to a continuous convex function on the rectangle \cite[p.~867, opening corollary]{GaleKleeRockafellar1968}. Indeed, the rectangle is a bounded polytope, and boundedness on its interior gives boundedness on bounded subsets, as required by the corollary. First take a small rectangle on each side of the seam. An interior midpoint comparison bounds the regularized function above, and a supporting affine function bounds it below. Thus each side has a finite continuous trace; the asymmetric midpoint triples identify the two traces. Next take a narrow rectangle spanning two controlled seam heights. Vertical convexity bounds its values above by those at the two heights, uniformly near the seam, and an affine support again bounds them below. The same corollary now gives a trace across the intervening interval. This justifies the boundary steps in Sections 2 and 3 of \path{round5/root/RATIONAL_REGULARIZATION_AND_SEAM.md}; its Section 4 combines trace curvature with the fifth-translation identities to obtain the contradiction. This endpoint requires a separate argument: $M$ diverges as $w\uparrow h$. The area for $w<h$ is $5813/153600+w/40<1/25$. The construction isolates the effect of the gap; the other seven seed hosts are absent.

%% file: sections/patch_obstructions.tex
\section{Potential obstructions on a separated patch}\label{sec:patch}
In grid units, put $P_*=(176,177)\times(96,97)$; physical points are obtained by dividing by $G=7680$. This patch is outside the region of Theorem~\ref{thm:replacement}(3). Retain every point of $S_0$. We first ask whether its potential can be retained at the same time, and then allow the potential to change.

\begin{theorem}\label{thm:fixedpatch}
Let $f_0$ be the potential of Appendix~\ref{geo:appendix-witness}. If an admissible support contains $S_0$ and any one point of $P_*/G$, its potential cannot agree on $S_0$ with $\lambda f_0+c$ for any $\lambda>0$. For the original equation margins, every uniform approximation $|f-f_0-c|\le\varepsilon$ on $S_0$ requires
\[
 \varepsilon\ge \frac{4056914807357245909}{2880000000000000000}.
\]
\end{theorem}
\begin{proof}
In this proof we write $f(A)$ for the value at physical point $A/G$.
Given $P=(X,Y)\in P_*$, set
\[
 U=(X,Y+1536),\qquad Z=(8,1310),\qquad
 V=\left(1536+\frac{2X+24}{5},\frac{2Y+3930}{5}\right).
\]
Both $U$ and $Z$ are in host~1 and $V$ is in host~5. These inclusions are strict even on the closed parameter box. Since $5(P-U)/G=(0,-1)$, the two repeated-endpoint $(2,3)$ rows force $f(P)=f(U)$. Also $(2P+3Z-5V)/G=(-1,0)$. Hence
\[
 2f(U)+3f(Z)-5f(V)\ge c_{2,3}\|P-Z\|^2/G^2.
\]
The endpoint distance still uses $P$. For $f_0$, write $L_0$ for the left side and put $E_0=L_0-\|P-Z\|^2/(5G^2)$ for the original margin. Of the five affine pieces in their printed order, the third, fifth and second are active at $U,Z,V$, respectively. All competing differences are affine in $(X,Y)$ and positive at all four corners; their smallest gap is $538097450699/(6\cdot10^{15})$.
Thus $E_0$ is a quadratic with coefficient $7/(125G^2)$ on each square and zero mixed coefficient. Both $E_0$ and $L_0$ are convex on the box. Their largest corner values are respectively
\[
 -\gamma=-\frac{4056914807357245909}{288000000000000000},
 \qquad -\frac{1351815996983665303}{96000000000000000}.
\]
For an affine copy the left side equals $\lambda L_0<0$, contradicting the row inequality for every positive margin. Now specialize to $c_{2,3}=1/5$. For $e=f-f_0$, the first bound gives $2e(U)+3e(Z)-5e(V)\ge\gamma$. A uniform error $\varepsilon$ after a constant shift bounds this expression above by $10\varepsilon$.
\end{proof}

\begin{theorem}\label{thm:convexpatch}
Give $P_*$ the grid fold $(0,-1536)$ and retain the nine seed folds. There is no finite convex $F:\mathbb R^2\to\mathbb R$ for which $f(x)=F((Gx-F_h)/192)$ on each host $h$ of $S_0\cup(P_*/G)$ satisfies the four inequalities with the original margins. Here $F_h$ is the grid fold of host $h$. The old values on $S_0$ may change.
\end{theorem}
The Lean proof also allows arbitrary positive margins here.
\begin{proof}
The certificate specifies 23 folded points $u_i$. Its exact weights are in the file \path{convex_obstruction_certificate.json} under \path{evidence/round7/patch/}. Its 45 positive directed weights $w_{ij}$ satisfy $\sum_j w_{ij}(u_j-u_i)=0$ at each of 16 sources. Jensen's inequality gives
$\sum_j w_{ij}(F(u_i)-F(u_j))\le0$ at each source. Some convex hulls cross gaps in the folded support: for example the midpoint of certificate points 6 and 11 lies outside every closed folded host. Convexity on each host separately would need additional justification here.

Seven positive weights $\theta_r$, summing to one, multiply seven equation rows written with the center term positive. Column addition cancels every one of the 23 potential values against the Jensen terms. For the original margins $c_r$, the remaining inequality is
\[
 0\le -\sum_r\theta_r c_r\|x_r-z_r\|^2,\qquad
 \sum_r\theta_r c_r\|x_r-z_r\|^2>9/100 .
\]
The finite checks recompute the barycenters, carries, column sums and distances exactly. To apply those rows on an open support one must still justify their limits.

\begin{center}\small
\begin{tabular}{rccc}
\hline
Row & Ordered hosts $(x,y,z)$ & Carry & Minimum interior slack\\
\hline
0 & $1,3,3$ & $(0,1)$ & $1$\\
28 & $7,3,4$ & $(1,0)$ & $1$\\
53 & $7,1,10$ & $(1,0)$ & $1/2$\\
62 & $7,1,1$ & $(1,0)$ & $1$\\
110 & $8,1,3$ & $(1,0)$ & $1$\\
114 & $8,1,1$ & $(1,0)$ & $1$\\
133 & $10,5,1$ & $(-1,0)$ & $1/2$\\
\hline
\end{tabular}
\end{center}
Host 10 is the patch. The last column gives the smallest grid slack in a supplied strictly interior triple, after division by the $\ell^1$ norm of each constraint normal. For each of the first six rows the stored triple $T_0$ lies on host boundaries. The file \path{CONVEX_STRICT_DOMAIN_INTERIORS.json} in \path{evidence/round7/analysis/} gives one strictly interior triple $T_1$ in the same three hosts with exactly the same carry. Set $T_t=(1-t)T_0+tT_1$. Every host slack is affine, hence positive for $0<t\le1$. The carry is affine in the whole triple and constant along this segment. Separate approximations of the three points would give no such guarantee. The physical endpoint norm converges in the same chart, and each host's fold is affine. A finite convex function on the entire plane is continuous, so the inequalities pass to the stated boundary values.

Row 133 is already interior. Even if its patch point $(353/2,193/2)$ alone is removed, translate the three grid points by $(t/8,0)$ for $0<t\le1$. All host slacks stay positive (check the two ends), the carry stays $(-1,0)$, and taking $t\downarrow0$ recovers the row. Row 53 approaches the different corner $(176,96)$ and its near-corner triples avoid the puncture. The same obstruction therefore survives this single puncture. The next subsection uses a different certificate to handle arbitrary singletons.
\end{proof}

Theorem~\ref{thm:convexpatch} includes shared positive-semidefinite quadratic profiles plus a maximum of affine functions. Admissibility on the full patch with an unrestricted potential remains open. Neither obstruction reduces the area of the published seed.

%% file: sections/singleton.tex
\subsection{Adding a single point when the old values may change}

Fix one point $P$ in the open grid rectangle $P_*$. A proof that moves the patch point during a limiting argument could require an entire curve of added points. We instead let the certificate depend on $P$ and keep that point fixed in every relation.

\begin{theorem}\label{thm:oneconvex}
Retain the nine seed folds and assign $P$ the fold $(0,-1536)$. For every $P\in P_*$, no globally finite convex $F:\mathbb R^2\to\mathbb R$ induces an admissible potential on $S_0\cup\{P/G\}$ by the formula in Theorem~\ref{thm:convexpatch}. This holds for any positive margins in the four ordered inequalities.
\end{theorem}
\begin{proof}
Set $(u,v)=P-(353/2,193/2)$. Keep rows 0, 28, 62 and 114 of the preceding certificate. They use only old hosts, and their simultaneous interior paths still apply. The two other triples are $(A,B(P),P)$ and $(P,V(P),Z)$, where, in grid units,
\[
\begin{aligned}
 A&=(7392,2668011983720/999963839), & Z&=(8,1310),\\
 B(P)&=(A+2P-(G,0))/3, & V(P)&=(2P+3Z+(G,0))/5.
\end{aligned}
\]
Their carries are $(1,0)$ for $(1,2)$ and $(-1,0)$ for $(2,3)$, respectively. In the second triple both old points are strictly inside their hosts for the whole closed parameter box.

The first triple needs a limit because $A$ lies on the left edge and the sloping cut of host 7. Let $A_t=(1-t)A+t(14999/2,6143/2)$ and replace $A$ by $A_t$ in the formula for $B(P)$ to obtain $B_t$. The terminal endpoint is strict in host 7, so every defining slack there is positive for $0<t\le1$. The center is affine in $(u,v,t)$; testing the box vertices gives normalized host-1 slack at least $64/3$ throughout. Thus $(A_t,B_t,P)$ is a permitted triple with the same carry for every $t>0$ up to one. Taking $t\downarrow0$ uses continuity of $F$ at the two folded old points and continuity of the physical endpoint distance. The value at the added point is fixed throughout.

For completeness, the finite identities that turn these six inequalities into a contradiction are as follows. The certificate gives 18 affine folded nodes $p_i(u,v)$, 33 positive directed weights $w_{ij}$, and six positive relation weights $\theta_r$. At each of 11 sources, $\sum_j w_{ij}(p_j-p_i)=0$. Jensen's inequality therefore gives $\sum_j w_{ij}(F(p_i)-F(p_j))\le0$. Add these inequalities to the six weighted relation inequalities with the center term positive. Every coefficient of $F(p_i)$ vanishes identically. Writing $x_r,z_r$ for the physical endpoints gives
\[
 0\le -E,\qquad E=\sum_r\theta_r c_r\|x_r-z_r\|^2.
\]
The file \path{UNIFORM_SINGLE_POINT_CERTIFICATE.json} under \path{round8/global_single/} supplies the rational polynomials. The checker expands the barycenter and cancellation identities coefficient by coefficient. For a polynomial $q=\sum a_{ij}u^iv^j$, it bounds $q$ below on the closed box by $a_{00}-\sum_{i+j>0}|a_{ij}|2^{-(i+j)}$. This verifies positivity of the weights and, at the original margins, $E>(9/100)\sum_r\theta_r$. For arbitrary positive margins the same weights and identities apply: multiply the original lower bound by the minimum ratio of new to original margins. Thus $E>0$, a contradiction. These Jensen inequalities use one convex function across the folded plane.
\end{proof}

\begin{theorem}\label{thm:tilt}
Suppose an admissible potential on the seed has the form
$\lambda_h F_0(q)+A_h+B_h q_1+C_h q_2$ on each host $h$, where $q=(Gx-F_h)/192$ and $F_0$ is the published quadratic plus the maximum of five affine functions. The coefficients may vary by host. No such potential extends admissibly even to one point $P/G$ with $P\in P_*$, for any positive margins.
\end{theorem}
\begin{proof}
Subtracting $(6144,1536)$ from each remote grid host places it inside host 3 with the same folded argument. Both repeated-endpoint $(2,3)$ rows force equality of values. On an open subset with one active affine piece, equality of these polynomial formulas first identifies the quadratic coefficients and then the affine coefficients. Likewise $P+(0,1536)$ lies inside host 1 and has the same forced value as $P$.

Compare the two traces on each of the following old seams. For the first pair use the horizontal seam through $(150,854)$; for pairs $(1,3),(2,3),(3,4),(4,5),(5,6)$ use the vertical seams through $(192,1000),(192,825),(1536,500),(1584,500),(1612,500)$, respectively. Exact half-box checks in \path{verify_hostwise_reduction.py} give an interval around each listed point with strict hosts on opposite sides and the same unique active seed piece on both sides. For a point $s$ of that interval and unit normal $n$, the midpoint triple $s-\epsilon n,s+\epsilon n,s+3\epsilon n$ is interior with zero carry for all sufficiently small $\epsilon>0$. In the limit it orders the two formula traces; reflection gives equality. On each vertical interval the tangential quadratic coefficient is $\lambda_h/7500$. Comparing coefficients yields a common $\lambda$, a common vertical coefficient $C$, and matching horizontal affine values at each seam. On the horizontal seam hosts 1 and 2 also have equal horizontal coefficients and intercepts.

In host 3 the grid triple $(499,500),(1001/2,500),(501,500)$ saturates the original $(1,3)$ margin $4/25$ inside one active piece. The affine perturbation cancels, so $\lambda\ge(25/4)c_{1,3}>0$. At a vertical seam the term of first order in the midpoint difference above is $(B_+-B_-)\epsilon/192$; the common smooth seed contribution and required margin are of second order. Hence the horizontal slopes are nondecreasing from left to right. The matching horizontal affine functions define one continuous convex piecewise-linear function $\psi(q_1)$, with breakpoints $1,8,33/4,403/48$ and the outer pieces extended linearly. Thus $\lambda F_0(q)+\psi(q_1)+Cq_2$ is a globally finite convex completion. It agrees with the remote copies by their translation identities and with the isolated patch value by the stem identity. Theorem~\ref{thm:oneconvex} applies.
\end{proof}

The reduction uses the scalar-plus-affine form on each old host. Whether the full seed admits the patch, or a positive-area portion of it, with an unrestricted finite potential remains open. A finite test illustrates the gap: on 29,138 specified points, including nine patch points, a rank assignment satisfies all 71,395,173 recorded relations. With $K$ the maximum rank, assign $8^{K-r}$ at rank $r$. Repeated rows have equal ranks; on each strict row at least one endpoint has lower rank than the center. Its value is then at least eight times the center value, giving surplus at least three, larger than the squared canonical distance. This construction supplies values only on the specified finite set. In a separate hostwise fit, five strict midpoint triples already fail inside the old seed.

%% file: sections/witness_appendix.tex
\section{Exact data for the nonconvex witness}\label{geo:appendix-witness}

The following data specify the set and potential in
Theorem~\ref{geo:witness}.  Coordinates in Tables~\ref{geo:hosts}
and~\ref{geo:cuts} are \emph{integer grid coordinates}, with
$G=7680$ and $s=192$.  For each row $r$, define
\[
 P_r=\{\xi\in\mathbb R^2:\ell_{r,i}<\xi_i<h_{r,i}\ (i=1,2),\quad
       \nu\cdot\xi<\eta\text{ for every cut listed for }r\}.
\]
The physical support is $T=\bigcup_{r=1}^{9}G^{-1}P_r$.
Every displayed inequality is strict: no rectangle edge, cut edge, or
vertex is included.  An unlisted cut imposes no additional condition.

\begin{table}[htbp]
\centering
\begin{tabular}{rrrrrrr}
\toprule
$r$ & $\ell_{r,1}$ & $\ell_{r,2}$ & $h_{r,1}$ & $h_{r,2}$ & $F_{r,1}$ & $F_{r,2}$\\
\midrule
1 & 0 & 854 & 192 & 1728 & 0 & 0 \\
2 & 120 & 792 & 192 & 854 & 0 & 0 \\
3 & 192 & 0 & 1536 & 1536 & 0 & 0 \\
4 & 1536 & 192 & 1584 & 854 & 0 & 0 \\
5 & 1584 & 192 & 1612 & 829 & 0 & 0 \\
6 & 1612 & 192 & 1728 & 760 & 0 & 0 \\
7 & 7392 & 2560 & 7500 & 3072 & 6144 & 1536 \\
8 & 7500 & 2560 & 7680 & 2622 & 6144 & 1536 \\
9 & 7500 & 2622 & 7680 & 3072 & 6144 & 1536 \\
\bottomrule
\end{tabular}
\caption{Host bounds and integer folds.  The fold $F_r$ is used only to
define the potential, not the canonical endpoint distance.}
\label{geo:hosts}
\end{table}

\begin{table}[htbp]
\centering
\begin{tabular}{rrrr}
\toprule
$r$ & $\nu_1$ & $\nu_2$ & $\eta$\\
\midrule
2 & -913348532 & -999963838 & -956617482509 \\
6 & 249990981 & 249297835 & 593473680822 \\
7 & -913348491 & -999963839 & -9419484029192 \\
\bottomrule
\end{tabular}
\caption{Additional cuts, each imposed as $\nu_1\xi_1+\nu_2\xi_2<\eta$.}
\label{geo:cuts}
\end{table}

For $x\in G^{-1}P_r$, put $U=(Gx-F_r)/s$.  With the coefficients below,
\begin{equation}\label{geo:exact-potential}
 f(x)=\frac{U_1^2+U_2^2}{7500}
       +\max_{1\le j\le5}(A_j+B_jU_1+C_jU_2).
\end{equation}
\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{2.0}
\small
\begin{tabular}{rccc}
\toprule
$j$ & $A_j$ & $B_j$ & $C_j$\\
\midrule
1 & $-\frac{1800074891370329}{15625000000000}$ & $\frac{939382881036569}{100000000000000}$ & $\frac{293109813321107}{31250000000000}$ \\
2 & $-\frac{6961169141955573}{62500000000000}$ & $\frac{4553619683979793}{500000000000000}$ & $\frac{2272993662416909}{250000000000000}$ \\
3 & $\frac{251558993262747}{200000000000000}$ & $\frac{190250997593}{1000000000000000}$ & $\frac{308952481917}{200000000000000}$ \\
4 & $\frac{158732239901571}{125000000000000}$ & $\frac{2222543632009}{1000000000000000}$ & $-\frac{3364226733827}{250000000000000}$ \\
5 & $\frac{1281297603}{1000000000}$ & $-\frac{1331987125941}{1000000000000000}$ & $-\frac{1066641666667}{1000000000000000}$ \\
\bottomrule
\end{tabular}
\caption{The five affine pieces, with all coefficients given exactly.}
\label{geo:planes}
\end{table}

The four certified margins are
\begin{equation}\label{geo:exact-margins}
 (c_{1,1},c_{1,2},c_{1,3},c_{2,3})
   =\left(\frac2{25},\frac3{25},\frac4{25},\frac15\right).
\end{equation}
In particular, $c=2/25$ is a common margin and
$\min_{(a,b)\in\mathcal W}c_{a,b}/(a+b)=1/25$.
The profile matrix in normalized folded coordinates is $Q=I/7500$.

The retained affine-piece sets from Lemma~\ref{geo:retained} are, in the
same host order,
\[
\begin{aligned}
K_{1}=\{3,5\} &\quad K_{2}=\{5\} &\quad K_{3}=\{1,2,3,4,5\}\\
K_{4}=\{2,3,4,5\} &\quad K_{5}=\{2,3,4,5\} &\quad K_{6}=\{2,3,4,5\}\\
K_{7}=\{1,2,3\} &\quad K_{8}=\{1,2\} &\quad K_{9}=\{1,2\}
\end{aligned}
\]
These sets are a reduction of proof obligations, not a modification of the
maximum in~\eqref{geo:exact-potential}.

\begin{table}[htbp]
\centering
\begin{tabular}{crrr}
\toprule
$(a,b)$ & Ordinary domains & Other domains & Center-piece certificates\\
\midrule
$(1,1)$ & 83 & 40 & 152 \\
$(1,2)$ & 82 & 30 & 95 \\
$(1,3)$ & 81 & 56 & 199 \\
$(2,3)$ & 112 & 129 & 499 \\
\midrule
Total & 358 & 255 & 945\\
\bottomrule
\end{tabular}
\caption{Exact coverage counts.  A domain includes an ordered host triple
and an integer carry; each nonordinary domain is checked for every retained
center piece.  Closed cut intersections are not removed by an emptiness test.}
\label{geo:coverage-counts}
\end{table}

Exact rational polygon clipping and the shoelace formula give
\begin{equation}\label{geo:exact-area}
 |T|=\frac{282918353529133263680930742057715446834281581186031}{6714294844437633789605602194146488205647271165952000}
 >\frac1{25}.
\end{equation}
The boundaries are finite unions of line segments and have area zero; their
omission is part of the pointwise definition, while the shoelace calculation
may use the polygon closures.

The machine-readable definition is
\path{source/data/witness.json} in the supplement.
The companion Verification and Reproducibility Report supplies the exact
file identities, replay instructions and checks. The mathematical
sufficiency of the certificates is proved in
Section~\ref{geo:certificates}.

%% file: references.bib
@misc{BarritzAIMR2026,
  author = {Barritz, Robert},
  title = {{AI Assisted Mathematical Research Public Release Standard (AIM-R Standard)}},
  year = {2026},
  month = oct,
  note = {Version 2.6, editorial edition 2, 31 October 2026; author's research protocol},
  publisher = {Zenodo},
  doi = {10.5281/zenodo.23844700},
  url = {https://doi.org/10.5281/zenodo.23844700}
}

@misc{BarritzReadability2026,
  author = {Barritz, Robert},
  title = {Organization and readability of mathematical papers prepared with {AI}},
  year = {2026},
  month = oct,
  note = {Version 1, 31 October 2026},
  publisher = {Zenodo},
  doi = {10.5281/zenodo.23844043},
  url = {https://doi.org/10.5281/zenodo.23844043}
}

@article{Behrend1946,
  author = {Behrend, F. A.},
  title = {On sets of integers which contain no three terms in arithmetical progression},
  journal = {Proceedings of the National Academy of Sciences of the United States of America},
  volume = {32},
  pages = {331--332},
  year = {1946},
  url = {https://pmc.ncbi.nlm.nih.gov/articles/PMC1078964/}
}

@misc{Yekhanin2026,
  author = {Yekhanin, Sergey},
  title = {Nonlinear fixed-distance codes via real lifts of moment configurations},
  year = {2026},
  eprint = {2610.19960},
  archivePrefix = {arXiv},
  primaryClass = {cs.IT},
  version = {1},
  note = {Version 1, 14 October 2026; Definition 2.1 and Lemma 2.3},
  doi = {10.48550/arXiv.2610.19960},
  url = {https://arxiv.org/abs/2610.19960v1}
}

@misc{EHPS2024,
  author = {Elsholtz, Christian and Hunter, Zach and Proske, Laura and Sauermann, Lisa},
  title = {Improving {Behrend}'s construction: Sets without arithmetic progressions in integers and over finite fields},
  year = {2024},
  eprint = {2406.12290},
  archivePrefix = {arXiv},
  primaryClass = {math.NT},
  version = {1},
  note = {Version 1, 18 June 2024; Proposition 2.2},
  doi = {10.48550/arXiv.2406.12290},
  url = {https://arxiv.org/abs/2406.12290v1}
}

@misc{Barritz2026,
  author = {Barritz, Robert},
  title = {A 65-cell torus construction for two weighted progression equations},
  year = {2026},
  month = nov,
  version = {2},
  note = {Candidate preprint, version 2, 23 November 2026},
  publisher = {Zenodo},
  doi = {10.5281/zenodo.24484772},
  url = {https://doi.org/10.5281/zenodo.24484772}
}

@misc{Kadlec2026,
  author = {Kadlec, Robert},
  title = {Five-Checker Machine-Verified Results on {Alp\"oge}'s {Riemann Hypothesis} Architecture: Sphere-Free {Behrend} Sets, Positive {$L$}-Function Windows, Sub-Polynomial Barriers, and Structural Decompression},
  year = {2026},
  month = nov,
  version = {1.1.0},
  note = {Release v1.1.0, 26 November 2026; Section 2},
  publisher = {Zenodo},
  doi = {10.5281/zenodo.24558569},
  url = {https://doi.org/10.5281/zenodo.24558569}
}

@article{Shapira2006,
  author = {Shapira, Asaf},
  title = {{Behrend}-type constructions for sets of linear equations},
  journal = {Acta Arithmetica},
  volume = {122},
  number = {1},
  pages = {17--33},
  year = {2006},
  doi = {10.4064/aa122-1-2},
  url = {https://www.impan.pl/shop/publication/transaction/download/product/82460}
}

@misc{GrhLeanSupplier2026,
  author = {{grh-lean contributors}},
  title = {{New/Reduction/Data/Existence.lean}: Pinned arithmetic supplier},
  year = {2026},
  howpublished = {Source file in the grh-lean repository},
  note = {Commit 72fead102f663d5c7a407964a13dc0cf9d977207; accessed 27 November 2026},
  url = {https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/Existence.lean}
}

@article{BobkovChistyakov2015,
  author = {Bobkov, Sergey G. and Chistyakov, Gennadiy P.},
  title = {On Concentration Functions of Random Variables},
  journal = {Journal of Theoretical Probability},
  volume = {28},
  pages = {976--988},
  year = {2015},
  doi = {10.1007/s10959-013-0504-1},
  url = {https://www-users.cse.umn.edu/~bobko001/papers/2015_JOTP_BC_Conc.functions.authors.03.07.2013.pdf}
}

@misc{GreenWolf2008,
  author = {Green, Ben and Wolf, Julia},
  title = {A note on {Elkin}'s improvement of {Behrend}'s construction},
  year = {2008},
  eprint = {0810.0732},
  archivePrefix = {arXiv},
  primaryClass = {math.CO},
  note = {Version 1, 5 October 2008},
  doi = {10.48550/arXiv.0810.0732},
  url = {https://arxiv.org/abs/0810.0732v1}
}

@misc{Elkin2008,
  author = {Elkin, Michael},
  title = {An Improved Construction of Progression-Free Sets},
  year = {2008},
  eprint = {0801.4310},
  archivePrefix = {arXiv},
  primaryClass = {math.NT},
  note = {Version 1, 28 January 2008},
  doi = {10.48550/arXiv.0801.4310},
  url = {https://arxiv.org/abs/0801.4310v1}
}

@article{FurediRuszinko2013,
  author = {F{\"u}redi, Zolt{\'a}n and Ruszink{\'o}, Mikl{\'o}s},
  title = {Uniform hypergraphs containing no grids},
  journal = {Advances in Mathematics},
  volume = {240},
  pages = {302--324},
  year = {2013},
  eprint = {1103.1691},
  archivePrefix = {arXiv},
  doi = {10.1016/j.aim.2013.03.009},
  url = {https://arxiv.org/abs/1103.1691},
  note = {Lemma 2.2 and the preceding definition}
}

@article{GaleKleeRockafellar1968,
 author={Gale, David and Klee, Victor and Rockafellar, R. Tyrrell},
 title={Convex functions on convex polytopes},
 journal={Proceedings of the American Mathematical Society},
 volume={19}, number={4}, year={1968}, pages={867--873},
 doi={10.1090/S0002-9939-1968-0230219-6}
}

@misc{ElsholtzRoth2026,
 author={Christian Elsholtz and Arnd Roth},
 title={A tower of reducible sets and new lower bounds for three-term progression-free sets in {$\mathbb{F}_p^n$} and in the integers},
 year={2026}, note={arXiv:2611.40206v1, 30 November 2026},
 url={https://arxiv.org/abs/2611.40206v1}
}
